\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{144D64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Entropy fluctuations and heat capacity at a random tunneling scale},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={transverse-field Ising model, Gaussian disorder, entropy fluctuations, heat capacity, tunneling, imaginary time}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25468577}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\texttt{#1}}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\sech}{sech}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Entropy fluctuations and heat capacity\\at a random tunneling scale}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
In a classical Ising model with independent standard Gaussian bonds and
free spins, the disorder variance of the total Gibbs entropy is bounded
by the mean heat capacity. We show that the ratio can grow without
bound in a transverse field. On an open chain at a fixed sufficiently
small positive field, we choose an exponentially decreasing temperature
at which the entropy approaches a mixture of zero and $\log 2$.
The mean heat capacity decays as the inverse square root of the chain
length. We determine its leading constant by isolating one tunneling
mode and proving a local limit estimate on the logarithmic energy scale.
Chains of triangles give a second example when the field may decrease
with size. On every finite graph the variance bound holds on average
after conditioning on the times and sites of all spin flips in one
sampled imaginary-time loop. A single spin configuration measured in
the computational basis is independent of the entropy.
\end{abstract}

\section{Entropy across samples and heat capacity within a sample}

A sample of random bonds determines a Gibbs state. Its entropy measures
the uncertainty in a thermal draw from an orthonormal energy eigenbasis.
How much does the entropy itself fluctuate as the bonds vary?
Let $p_k$ be the Gibbs probabilities of individual eigenstates, counting
multiplicities. For $k$ drawn with probabilities $p_k$, the mean of
$-\log p_k$ is the entropy $S$, and its variance is the heat capacity
$C$. Can the variance of the mean across disorder samples exceed the
average variance within a sample?

Take a finite graph $G=(V,\mathcal E)$ with $n$ sites and no fixed spins.
On $(\mathbb C^2)^{\otimes n}$ use Pauli matrices $X_i,Y_i,Z_i$ with
eigenvalues $\pm1$. Our Hamiltonian is $H=-K$, where
\[
 K=\sum_{e=ij\in\mathcal E}J_e Z_i Z_j+\Gamma\sum_{i\in V}X_i .
\]
The $J_e$ are independent standard real Gaussians, $\Gamma\ge0$ is
deterministic, and $0<\beta<\infty$ is the inverse temperature. Put
$\mathcal Z=\Tr e^{\beta K}$, $\rho=e^{\beta K}/\mathcal Z$ and
$\langle U\rangle=\Tr(\rho U)$. With natural logarithms and $k_B=1$,
the total quantities are
\[
 S=-\Tr(\rho\log\rho)=\log\mathcal Z-\beta\langle K\rangle,
 \qquad C=\beta^2\big(\langle K^2\rangle-\langle K\rangle^2\big).
\]
These formulas follow from $-\log\rho=(\log\mathcal Z)I-\beta K$.
We write $\E_J$ and $\Var_J$ for the disorder average and variance.

At $\Gamma=0$ we will prove $\Var_J S\le \E_J C$. At positive field,
even a chain can have a random pair of low levels with a splitting far
below the temperature in some samples and far above it in others.
Both groups have little heat capacity. Their entropies differ by
nearly $\log 2$.

\begin{theorem}[Open chain at fixed field]\label{thm:chain}
Take the open chain on $m+1$ sites. Fix $\Gamma>0$ such that
\[
 W=\log(|J_1|/\Gamma),\qquad \mu=\E_J W>0,\qquad
 \sigma^2=\Var_J W .
\]
For each fixed $\alpha\in\R$ take
\begin{equation}\label{eq:window}
 \beta=\Gamma^{-1}\exp(m\mu+\alpha\sigma\sqrt m).
\end{equation}
Let $N$ be standard normal, with distribution function $\Phi$ and
density $\phi$. As $m\to\infty$,
\begin{align}
 S &\ \Longrightarrow\ (\log 2)\,\mathbf 1_{\{N>\alpha\}}
       \quad\text{with convergence of the first two moments},\label{eq:S}\\
 \Var_J S &\ \longrightarrow\ (\log 2)^2\Phi(\alpha)\Phi(-\alpha),
 \qquad
 \sqrt m\,\E_J C\ \longrightarrow\ \frac{\log 2}{\sigma}\phi(\alpha).
 \label{eq:heat}
\end{align}
In particular, $\Var_J S/\E_J C$ grows proportionally to $\sqrt m$.
\end{theorem}

The drift condition holds for $0<\Gamma<\exp(\E_J\log|J_1|)$.
The logarithm of an absolute Gaussian has finite, positive variance.
Thus even a constant allowed to depend on such a fixed field cannot
bound the ratio uniformly in length and temperature. The temperature
in \eqref{eq:window} depends on the length alone once the field and
$\alpha$ are chosen. This example leaves a fixed-temperature comparison
undecided.

There is a general bound if one observes part of an imaginary-time
path. To state it, start a spin configuration $z\in\{-1,1\}^V$ at time
zero and flip one spin at each of a finite ordered list $F$ of times
in $(0,\beta)$ marked by sites. Require even counts at every site so
the path $z(t)$ closes. Given $J$, draw $(z,F)$ with density
\begin{equation}\label{eq:path}
 \frac{\Gamma^{|F|}}{\mathcal Z}
 \exp\!\left(\sum_{e=ij}J_e\int_0^\beta z_i(t)z_j(t)\,dt\right)
\end{equation}
against counting measure on $z$ and site lists and Lebesgue measure
on the ordered times. The empty list has prefactor $1/\mathcal Z$.
Section~\ref{sec:posterior} proves normalization. Expectations without
a subscript use the joint law including the disorder.

\begin{theorem}[Conditioning on the flips]\label{thm:posterior}
On every finite graph in the model above, for all $\Gamma\ge0$ and
$0<\beta<\infty$,
\begin{equation}\label{eq:conditional}
 \E\Var(S\mid F)\le \E_J C.
\end{equation}
The initial configuration $z$ has the computational-basis measurement
law of $\rho$ given $J$. Under the joint law it is uniform and
independent of $(S,F)$. In particular, at $\Gamma=0$,
\begin{equation}\label{eq:classical}
 \Var_J S\le \E_J C .
\end{equation}
\end{theorem}

The record $F$ omits the initial configuration. Its information about
$S$ has a quantitative interpretation on the open chain. By total
variance,
\[
 \Var_J S=\E\Var(S\mid F)+\Var(\E[S\mid F]).
\]
By \eqref{eq:heat} and \eqref{eq:conditional}, the first term goes
to zero under \eqref{eq:window}. The second accounts for the full
limiting variance $(\log 2)^2\Phi(\alpha)\Phi(-\alpha)$. Conditioning
only on $z$ leaves the entropy variance unchanged at every size.

On an open chain all bond signs can be removed by changing spin axes.
To include frustration, form $G_m$ from $m$ triangles in a line.
Each consecutive pair shares exactly one vertex, nonconsecutive
triangles are disjoint, and there are no other edges. Each interior
triangle uses two distinct shared vertices. Then $n=2m+1$ and each
triangle has a negative product of bond signs independently with
probability $1/2$.

\begin{theorem}[Chain of triangles]\label{thm:triangles}
For $G_m$ there is a finite constant $a$, given in
\eqref{eq:atriangle}, such that with
$\beta=\Gamma^{-(2m+1)}e^{-ma}$,
\[
 \lim_{m\to\infty}\lim_{\Gamma\downarrow0}\Var_J S
     =\tfrac14(\log 2)^2,\qquad
 \lim_{m\to\infty}\lim_{\Gamma\downarrow0}\E_J C=0 .
\]
Both limits hold along a common deterministic choice of positive
fields $\Gamma_m\downarrow0$.
\end{theorem}

The triangle result averages over all bond signs and magnitudes. The
order of limits allows the field to depend on size. Neither example
requires an assertion about spin-glass order.

\subsection*{The gap and the thermal observables}

Fisher and Young \cite[eqs.~(69)--(71), (83)]{FY} and Monthus
\cite[eqs.~(122)--(124), (136)--(137)]{Monthus} predicted a Gaussian
law for the logarithm of the ordered chain's gap by renormalization.
For independent bonds and a constant field, their extensive mean and
variance for the negative logarithm have coefficients $\mu$ and
$\sigma^2$. A related prediction for Majorana end states in disordered
wires appears in Brouwer et al.\ \cite[eqs.~(9), (18)]{Brouwer}.
Taking the Gaussian prediction as a local density and retaining the
lowest pair of levels suggests both limits in \eqref{eq:heat}.

Two issues arise in justifying this calculation. The total entropy
can grow with $m$, so exceptional spectra matter for its second moment.
Also, the heat capacity is appreciable only in a window of bounded
width in the logarithm of the rescaled splitting. Weak convergence on
the $\sqrt m$ scale does not determine the mass in that window.
In Section~\ref{sec:chain} a rank-one completion of an inverse
bidiagonal matrix isolates the small mode with a simultaneous bound on
the rest of the spectrum. Its logarithm is a sum of bond terms with a
correction from the two ends. Truncating that correction makes it
possible to condition on the ends and apply a density limit to the
middle of the chain.

Section~\ref{sec:posterior} proves the conditional inequality by
applying the Brascamp--Lieb variance bound to the disorder given a
loop. The key estimate compares the entropy gradient in the inverse
Hessian of this conditional law to a thermal variance. In
Section~\ref{sec:triangles} the small-field expansion takes the place of
the chain solution. An integral over flip times factors the leading
tunneling coefficient even in the presence of frustrated triangles.

\section{An open chain at fixed field}\label{sec:chain}

\subsection{Exact modes}

On the chain number the sites from $1$ to $n=m+1$ and the bond
$(j,j+1)$ by $j$. Conjugating by $X_i$ changes the sign of $Z_i$
and fixes every transverse term. Starting at one end, choose these
changes successively to make all bonds nonnegative. This preserves the
spectrum for each sample.

The open boundary permits the following direct version of the
free-fermion reduction. Define
\[
 a_j=\Big(\prod_{k<j}X_k\Big)Z_j,\qquad
 b_j=\Big(\prod_{k<j}X_k\Big)Y_j .
\]
These $2n$ operators are Hermitian involutions and any two distinct
ones anticommute. Indeed, for different sites the string for the later
one has a single $X$ at the earlier site that anticommutes with its
$Z$ or $Y$. The Pauli identities give
$i a_j b_j=X_j$ and $i b_j a_{j+1}=Z_jZ_{j+1}$. Thus
\[
 K=i a^{\mathsf T}B b,\qquad B_{jj}=\Gamma,\qquad
 B_{j+1,j}=-|J_j|,
\]
with all other entries zero. Write $0<s_1\le\cdots\le s_n$ for the
singular values of $B$. In a real singular value decomposition the
two orthogonal matrices rotate $a$ and $b$ to families $a',b'$ with
the same anticommutation relations. Then
$K=\sum_j s_j i a'_jb'_j$. The involutions $i a'_jb'_j$ commute,
and conjugation by $a'_j$ reverses just the $j$th sign. Every joint
sign pattern has the same multiplicity, hence multiplicity one by
dimension. In particular the energy gap of $H$ is $2s_1$.

The partition function is $\prod_j 2\cosh(\beta s_j)$. Define
\begin{equation}\label{eq:hc}
 h(x)=\log(2\cosh x)-x\tanh x,\qquad c(x)=x^2\sech^2 x .
\end{equation}
The product gives $S=\sum_j h(\beta s_j)$ and
$C=\sum_j c(\beta s_j)$. Both functions are bounded on $[0,\infty)$
and decay exponentially at infinity. Indeed,
$h(x)=\log(1+e^{-2x})+2x/(1+e^{2x})$ and
$c(x)\le 4x^2e^{-2x}$.

\subsection{Isolating the lowest mode}

Igl\'oi and Rieger give a product approximation to the gap with
normalization at both ends
\cite[eqs.~(4.1)--(4.2)]{IR}. See also Kantha and Laflorencie
\cite[eqs.~(30)--(31)]{KL} for the parity gap. Juh\'asz
\cite[eqs.~(20), (27)--(28)]{Juhasz} gives deterministic bounds for
general open chains. We use a direct matrix estimate to control the
error in the product approximation and the contribution of all
higher modes on a common event.

Put $W_j=\log(|J_j|/\Gamma)$ and $T_k=\sum_{j=1}^k W_j$,
with $T_0=0$. The following expressions are defined almost surely.
For $0\le b\le m$ set
\begin{equation}\label{eq:end}
 R_b^2=\left(\sum_{k=0}^b e^{-2T_k}\right)
         \left(\sum_{k=0}^b e^{-2(T_m-T_{m-k})}\right),\qquad R_b>0 .
\end{equation}
For $2b<m$ this uses only the two disjoint sets of $b$ end bonds.

\begin{lemma}[Truncation at the ends]\label{lem:modes}
Under the assumptions of Theorem~\ref{thm:chain}, there are constants
$D,A>0$ such that, with $b=\lceil A\log m\rceil$, the following
estimates hold for every sufficiently large $m$ on an event of
probability at least $1-O(m^{-7})$.
\begin{align}
 s_2&\ge \frac{\Gamma}{n m^D},\qquad 0\le\log R_b=O(\log m),
 \label{eq:separation}\\
 \log(\beta s_1)&=\alpha\sigma\sqrt m-(T_m-m\mu)-\log R_b+O(m^{-4}).
 \label{eq:small}
\end{align}
The error bounds are uniform on the indicated event of high probability.
\end{lemma}

\begin{proof}
For small $t>0$,
$q=\E_J\exp(-t(W-\mu/2))<1$. The expectation is finite for
$0<t<1$ by integrability of $|J_1|^{-t}$ at zero, and its derivative
at zero is $-\mu/2$. Choose $D$ with $tD>10$. Consider the event
$\mathcal B_m$ that simultaneously
\begin{equation}\label{eq:drift}
 T_j-T_i\ge \tfrac12\mu(j-i)-D\log m
 \quad (0\le i<j\le m).
\end{equation}
For one interval the probability of failure is bounded by
$m^{-tD}q^{j-i}$ by the exponential Markov inequality. Summing over
intervals gives $\Prob(\mathcal B_m^c)=O(m^{-7})$.

Index the rows and columns of $B^{-1}$ from $0$ to $m$. Solving
the triangular system one row at a time gives
\[
 (\Gamma B^{-1})_{ij}=
 \begin{cases}
 e^{T_i-T_j},&i\ge j,\\
 0,&i<j.
 \end{cases}
\]
Complete this matrix by filling the strict upper triangle with
$e^{T_i-T_j}$. On $\mathcal B_m$ the added entries are at most $m^D$,
so the operator norm of the change is at most $nm^D$ by the Frobenius
bound. The completion is the outer product of $(e^{T_i})_i$ and
$(e^{-T_j})_j$. Its sole nonzero singular value is
\[
 \left(\sum_{i=0}^m e^{2T_i}\right)^{1/2}
 \left(\sum_{j=0}^m e^{-2T_j}\right)^{1/2}=e^{T_m}R_m .
\]
The two largest singular values of $\Gamma B^{-1}$ are
$\Gamma/s_1$ and $\Gamma/s_2$. The singular value perturbation bound
therefore gives
\[
 \left|\Gamma/s_1-e^{T_m}R_m\right|\le nm^D,\qquad
 \Gamma/s_2\le nm^D .
\]
Since $e^{T_m}R_m\ge e^{m\mu/2}m^{-D}$ on $\mathcal B_m$, taking
logarithms in the first estimate costs an exponentially small error.

Finally choose $A$ with $A\mu>2D+5$. In each sum in \eqref{eq:end}
the part from $b+1$ through $m$ is at most
$m^{2D}\sum_{k>b}e^{-\mu k}=O(m^{-5})$ by \eqref{eq:drift}.
Each retained sum lies between $1$ and $(b+1)m^{2D}$. Thus
$\log R_m-\log R_b=O(m^{-5})$ and $\log R_b=O(\log m)$.
Substitution of \eqref{eq:window} gives \eqref{eq:small}.
\end{proof}

\subsection{Entropy and the local heat-capacity limit}

\begin{proof}[Proof of Theorem~\ref{thm:chain}]
On $\mathcal B_m$, inequality \eqref{eq:separation} gives
$\beta s_j\ge e^{m\mu/2}$ for $j\ge2$ and all sufficiently large
$m$, since $\alpha$ is fixed. The entire contribution of these
modes to each of $S$ and $C$ is then smaller than any inverse
power of $m$. On $\mathcal B_m^c$, boundedness of $h$ and $c$
bounds the contributions to $\E_J S^2$ and $\E_J C$ by
$O(n^2m^{-7})$ and $O(nm^{-7})$, respectively.

By \eqref{eq:small} and the central limit theorem,
\[
 \frac{\log(\beta s_1)}{\sigma\sqrt m}
 \ \Longrightarrow\ \alpha-N .
\]
The map $v\mapsto h(e^v)$ has limits $\log 2$ at $-\infty$ and
zero at $+\infty$. Outside any fixed neighborhood of zero in the
rescaled variable, convergence to the corresponding endpoint is
uniform as $m$ grows. The limiting law gives zero mass to the
threshold. This yields \eqref{eq:S} for the first mode, including
moment convergence by boundedness. The other modes vanish in
$L^2$ by the preceding estimates. This proves the entropy claims.

For heat capacity put $g(v)=c(e^v)$. Its derivative,
$2x^2\sech^2 x(1-x\tanh x)$ at $x=e^v$, is bounded. In addition,
\begin{equation}\label{eq:mass}
 g(v)=-\frac{d}{dv}h(e^v),\qquad \int_{\R}g(v)\,dv=\log 2 .
\end{equation}
Write $L_m=\alpha\sigma\sqrt m-(T_m-m\mu)-\log R_b$.
The error in replacing $g(\log(\beta s_1))$ by $g(L_m)$ is
$O(m^{-4})$ on $\mathcal B_m$ and bounded everywhere. It follows that
\begin{equation}\label{eq:replace}
 \E_J C=\E_J g(L_m)+o(m^{-1/2}).
\end{equation}
This is an unconditional replacement. Conditioning on $\mathcal B_m$
could change the law of the middle increments.

Let $\mathcal F_b$ be generated by the first and last $b$ increments,
and put $r=m-2b$. Write
\[
 L_m=y-\sum_{j=b+1}^{m-b}(W_j-\mu),\qquad
 y=\alpha\sigma\sqrt m-\log R_b-
 \sum_{j\in\{1,\dots,b\}\cup\{m-b+1,\dots,m\}}(W_j-\mu).
\]
Here $y$ is $\mathcal F_b$-measurable. The last sum in its definition
has variance $2b\sigma^2$, and $\log R_b=O(\log m)$ with probability
tending to one. Consequently $y/(\sigma\sqrt r)\to\alpha$ in
probability.

The centered middle sum divided by $\sigma\sqrt r$ is independent
of $\mathcal F_b$ and has a density $p_r$ with
$\sup_x|p_r(x)-\phi(x)|\to0$. For completeness, $W$ has density
\[
 w\longmapsto \sqrt{2/\pi}\,\Gamma e^w
   \exp\!\big(-\Gamma^2e^{2w}/2\big).
\]
It has an integrable derivative and moments of every order. The
characteristic function $f$ of $(W-\mu)/\sigma$ thus satisfies
$f(t)=O(|t|^{-1})$ at infinity by integration by parts. In particular
$f\in L^2(\R)$. Continuity of $f$ and absolute continuity of the law give
$q_\delta=\sup_{|t|\ge\delta}|f(t)|<1$ for every $\delta>0$.
Indeed equality in $|\E e^{it(W-\mu)/\sigma}|\le 1$ would force that
phase to be constant almost surely. Near zero,
$f(t)=1-t^2/2+o(t^2)$. Hence for sufficiently small $\delta$,
$|f(t/\sqrt r)|^r\le e^{-t^2/4}$ on $|t|\le\delta\sqrt r$.
On the complement,
\[
 \int_{|t|>\delta\sqrt r}|f(t/\sqrt r)|^r\,dt
 \le\sqrt r\,q_\delta^{\,r-2}\norm{f}_2^2 .
\]
This proves $L^1$ convergence of $f(t/\sqrt r)^r$ to $e^{-t^2/2}$,
so Fourier inversion gives the asserted uniform density limit.

Changing variables in the conditional expectation now yields
\begin{equation}\label{eq:local}
 \sigma\sqrt r\,\E[g(L_m)\mid\mathcal F_b]
   =\int_{\R}g(v)\,p_r\left(\frac{y-v}{\sigma\sqrt r}\right)\,dv .
\end{equation}
For each fixed $v$, the density factor tends to $\phi(\alpha)$ in
probability and is uniformly bounded for large $r$. Its expectation
therefore converges as well. Integrating against $g$ using
\eqref{eq:mass}, and recalling $r/m\to1$, proves the heat-capacity
limit in \eqref{eq:heat} by \eqref{eq:replace}. Each finite chain
has strictly positive heat capacity because $K$ is nonscalar and
$\rho$ has full rank. Taking the ratio completes the proof.
\end{proof}

\section{Conditioning on an imaginary-time loop}\label{sec:posterior}

The comparison in Theorem~\ref{thm:posterior} relies on the
normalizing factor $\mathcal Z^{-1}$ in \eqref{eq:path}. It adds
the Hessian of $\log\mathcal Z$ to the curvature of the Gaussian
density in the conditional law of the bonds. We first justify the
path law and determine what can be discarded from a loop without
losing information about $S$.

\subsection{The path law and spin symmetry}

Write $D_0=\sum_{e=ij}J_eZ_iZ_j$ and $V_X=\sum_i X_i$.
Expand $e^{\beta K}$ in $\Gamma V_X$ while keeping $D_0$ in the
exponentials between insertions. With $t_0=0$, the term with $k$
insertions is
\[
 \Gamma^k\!\int_{0<t_1<\cdots<t_k<\beta}
 e^{(\beta-t_k)D_0}
 \prod_{j=k,\ldots,1}\left(V_X e^{(t_j-t_{j-1})D_0}\right)\,
 dt_1\cdots dt_k ,
\]
where factors run from $k$ down to $1$ from left to right.
The term for $k=0$ is $e^{\beta D_0}$.
The series follows by iterating the integral equation for
$e^{tK}$. Its terms in norm are bounded by
$e^{\beta\norm{D_0}}(\beta\Gamma n)^k/k!$.
In the joint $Z_i$ basis each insertion of an $X_i$ flips the
corresponding spin with matrix element one. The diagonal matrix
element at $z$ therefore sums precisely the weights of paths starting
and ending at $z$. The diagonal exponentials give the integral in
\eqref{eq:path}. Taking the trace and dividing by $\mathcal Z$
proves normalization, and retaining the initial $z$ gives marginal
$\langle z|\rho|z\rangle$ given $J$. For a related Poisson path
representation with Gaussian disorder in a mean-field model,
see Crawford \cite[p.~11]{Crawford}.

For $\eta\in\{-1,1\}^V$ apply
\[
 z_i\longmapsto \eta_i z_i,\qquad
 J_{ij}\longmapsto \eta_i\eta_jJ_{ij},\qquad F\longmapsto F .
\]
The corresponding transformation of $K$ is conjugation by
$\prod_{i:\eta_i=-1}X_i$. This is the gauge symmetry of the
transverse-field model studied by Morita, Ozeki and Nishimori
\cite[eqs.~(6)--(9)]{MON}. It preserves $\mathcal Z$ and $S$.
It also preserves the Gaussian prior and every path weight, since the
entire path changes by the same static spin signs. For any event
depending on $(S,F)$, its joint probability with $z=z_0$ is therefore
the same for all $z_0$. Summing over the $2^n$ choices proves
uniformity and independence. In particular,
\begin{equation}\label{eq:discard}
 \Var(S\mid F,z)=\Var(S\mid F)\qquad\text{almost surely}.
\end{equation}

\subsection{A covariance bound for the entropy gradient}

Let $M=\nabla_J^2\log\mathcal Z$. For Hermitian matrices $U,V'$ put
$\bar U=U-\langle U\rangle I$ and define the centered Duhamel form
\[
 (U,V')_\rho=\int_0^1
  \Tr\!\left(\rho^t\bar U\rho^{1-t}\overline{V'}\right)\,dt .
\]
This is a real symmetric positive semidefinite form. Cyclicity and the
substitution $t\mapsto1-t$ give symmetry, and in an eigenbasis of
$\rho$ the quadratic form integrates a sum of $|\bar U_{ij}|^2$
with positive weights $p_i^t p_j^{1-t}$.

\begin{lemma}\label{lem:gradient}
For every realization of the bonds,
\[
 M\succeq0,\qquad
 (\nabla_J S)^{\mathsf T}(I+M)^{-1}\nabla_J S\le C .
\]
\end{lemma}
\begin{proof}
Let $U_e=\beta Z_i Z_j$ for $e=ij$. The derivative of the
exponential is
\[
 \partial_e e^{\beta K}
   =\int_0^1 e^{t\beta K}U_e e^{(1-t)\beta K}\,dt .
\]
Taking traces gives $\partial_e\log\mathcal Z=\langle U_e\rangle$.
For a differentiable observable $A$ the quotient rule gives
$\partial_e\langle A\rangle=\langle\partial_e A\rangle+(U_e,A)_\rho$.
Consequently $M_{ef}=(U_e,U_f)_\rho$. Differentiating
$S=\log\mathcal Z-\langle\beta K\rangle$ cancels the two terms
$\langle U_e\rangle$ and leaves $\partial_e S=(U_e,-\beta K)_\rho$.
Since $K$ commutes with $\rho$, $(-\beta K,-\beta K)_\rho=C$.
Adjoining $-\beta K$ to the family $U_e$ gives the positive
semidefinite Gram matrix
\[
 \begin{pmatrix}M&\nabla_J S\\(\nabla_J S)^{\mathsf T}&C\end{pmatrix}.
\]
Adding $I$ to the first diagonal block and taking its Schur complement
proves the inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:posterior}]
Conditional on $(F,z)$ the integrated products
$\ell_e=\int_0^\beta z_i(t)z_j(t)\,dt$ are fixed with
$|\ell_e|\le\beta$. By \eqref{eq:path} the density of $J$ is
proportional to $e^{-U(J)}$, where
\[
 U(J)=\tfrac12\norm{J}_2^2+\log\mathcal Z-J\cdot\ell,\qquad
 \nabla^2 U=I+M\succeq I .
\]
Here $U$ is smooth and uniformly convex, so the conditional law has
Gaussian tails. The Brascamp--Lieb variance inequality, in the form
of Carlen, Cordero-Erausquin and Lieb \cite[eq.~(1.3)]{CCL}, bounds
the variance of a smooth function by the mean of its gradient
quadratic form with matrix $(\nabla^2 U)^{-1}$. The entropy is smooth
and bounded by $n\log 2$. Its gradient has at most linear growth,
since the Duhamel pairing with $-\beta K$ reduces by commutation to
an ordinary centered trace and $\norm{K}\le\sum_e|J_e|+n\Gamma$.
Thus all needed integrals are finite. One can first multiply $S$ by
a smooth cutoff equal to one on a ball of radius $R$, zero outside
the ball of radius $2R$ and with gradient $O(1/R)$, then let
$R\to\infty$ by dominated convergence. Applying the inequality and
Lemma~\ref{lem:gradient} gives
\[
 \Var(S\mid F,z)\le
 \E\!\left[(\nabla_J S)^{\mathsf T}(I+M)^{-1}\nabla_J S\mid F,z\right]
 \le \E[C\mid F,z].
\]
For an edgeless graph the left side vanishes directly. Averaging and
using \eqref{eq:discard} proves \eqref{eq:conditional}. At zero
field the only record of positive probability is the empty record,
so the left side reduces to $\Var_J S$.
\end{proof}

\section{Tunneling through a chain of triangles}\label{sec:triangles}

The triangles allow a second way to obtain a random splitting on an
exponentially broad range of scales. At each fixed size the leading
tunneling coefficient is a sum over all orders of spin flips. We
will express the sum as a single integral that factors over the
triangles, including those with a frustrated bond.

\subsection{The leading splitting at fixed size}

Fix $m\ge1$. Use $D_0(z)$ for the value of the diagonal operator
$D_0$ at $z$, and let $E=\max_z D_0(z)$. Almost surely there is just
one maximizing pair $\{z,-z\}$. Indeed, two configurations with
identical edge products differ only by a global sign by connectedness.
For every other pair the difference of energies is a nonzero Gaussian
linear form, and there are only finitely many pairs.

For a permutation $\pi$ of the $n$ sites, write $z^{\pi,k}$ for the
configuration obtained from $z$ by flipping the first $k$ sites of
$\pi$. Set
\begin{equation}\label{eq:perm}
 A(G_m,J)=\sum_\pi \prod_{k=1}^{n-1}
         \frac{1}{E-D_0(z^{\pi,k})} .
\end{equation}
Each denominator is strictly positive, and the choice of representative
$z$ is immaterial. This is the single-spin-flip term of the usual
resolvent expansion for a symmetric pair, as in Maceira, Mila and
M\"uller \cite[Appendix~A, eqs.~(A7)--(A10)]{MMM}. For a permutation
sum on unweighted trees see Altshuler, Krovi and Roland
\cite[pp.~19--20]{AKR}. We give the expansion here to specify the
coefficient and the order of limits.

\begin{lemma}\label{lem:split}
At fixed $m$, almost surely as $\Gamma\downarrow0$ the two largest
eigenvalues of $K$ have difference
$2\Gamma^n(A(G_m,J)+o(1))$. All other eigenvalues stay a positive
distance below them, with the distance allowed to depend on $m,J$.
\end{lemma}

\begin{proof}
Let $P$ project onto the span of the two maximizing basis vectors and
let $Q=I-P$. Since $n\ge3$, $PV_XP=0$. The gap between $E$ and the
spectrum of $QD_0Q$ on $Q$ is positive. For $\lambda$ in a fixed small
neighborhood of $E$ and $\Gamma$ sufficiently small, eliminate the
$Q$ component of an eigenvector. This gives the eigenvalue equation
on $P$ with effective matrix
\[
 EI+\Gamma^2PV_XQ(\lambda-QKQ)^{-1}QV_XP ,
\]
where the inverse acts on $Q$. Global spin flip $\prod_i X_i$
interchanges the two basis vectors and commutes with $K$.
Thus the diagonal corrections are equal, say $d(\lambda,\Gamma)$,
and the two off-diagonal entries are equal, say $w(\lambda,\Gamma)$.
The uniformly bounded resolvent gives
$\partial_\lambda d=O(\Gamma^2)$ in this neighborhood.

Expand the resolvent in a convergent Neumann series about
$(\lambda-QD_0Q)^{-1}$. The term of total order $k$ in $\Gamma$
uses $k$ spin flips with every intermediate configuration in $Q$.
A path from $z$ to $-z$ needs at least $n$ flips. At order $n$ each
site flips once, and the intermediate resolvent factors are precisely
$(\lambda-D_0(z^{\pi,k}))^{-1}$ for $1\le k<n$. The tail from
higher orders is $O(\Gamma^{n+1})$ uniformly near $E$ by the resolvent
bound. Therefore
$w(\lambda,\Gamma)=\Gamma^n(A(G_m,J)+o(1))$ as
$(\lambda,\Gamma)\to(E,0)$.

At $\Gamma=0$ there is a simple eigenvalue $E$ in each of the
symmetric and antisymmetric sectors of global spin flip. Continuity
of the eigenvalues in each sector gives two continuations
$\lambda_\pm\to E$, with the rest separated. They satisfy
\[
 \lambda_\pm=E+d(\lambda_\pm,\Gamma)\pm w(\lambda_\pm,\Gamma).
\]
Subtracting and using the mean value theorem for $d$ gives
\[
 \big(1-\partial_\lambda d(\xi,\Gamma)\big)(\lambda_+-\lambda_-)
    =2\Gamma^n(A(G_m,J)+o(1))
\]
for an intermediate $\xi$. The factor on the left tends to one,
which proves the claim.
\end{proof}

\subsection{Factorization at a shared vertex}

Put $L_{ij}=J_{ij}z_i z_j$ and pin one vertex $o$ of the first
triangle at time $t_o=0$. Then
\begin{equation}\label{eq:pinned}
 A(G_m,J)=\int_{\R^{n-1}}
 \exp\!\left(-2\sum_{ij\in\mathcal E}L_{ij}|t_i-t_j|\right)
 \prod_{i\ne o}dt_i .
\end{equation}
To verify this formula, order the real times as
$t_{\pi(1)}<\cdots<t_{\pi(n)}$. The ordered region has coordinates
$u_k=t_{\pi(k+1)}-t_{\pi(k)}>0$. Reconstruction by consecutive
addition to the right of $o$ and subtraction to the left gives
absolute Jacobian one. Each edge spans the gaps for which exactly one
endpoint lies among the first $k$ sites. The coefficient of $u_k$
in $2\sum L_{ij}|t_i-t_j|$ is therefore
\[
 2\sum_{ij\text{ crossing the first }k\text{ sites}} L_{ij}
   =E-D_0(z^{\pi,k})>0 .
\]
Individual $L_{ij}$ can be negative. Positivity of each cut sum
suffices to integrate the gaps independently, giving the summand
of \eqref{eq:perm}. The ordering regions cover the domain up to
a null set, which proves \eqref{eq:pinned}.

Each triangle can attain its own maximum simultaneously with its
predecessors. Choose a local maximizing configuration and use an
overall sign to match the one shared spin. Consequently the global
maximum is the sum of the local maxima, and any global maximizer
maximizes every triangle separately. The local edge products are
unique almost surely by the same finite-pair argument. Hence the
three $L_{ij}$ on each triangle depend only on its three bonds.

Integrate the two new times of the last triangle in \eqref{eq:pinned}
while keeping its shared vertex time fixed. Translation by that time
gives the one-triangle integral with a pinned vertex. Its value is
independent of the choice of pin by \eqref{eq:perm}. Repeating the
integration backwards gives
\[
 A(G_m,J)=\prod_{i=1}^m A_i ,
\]
where $A_i$ are independent copies of the single-triangle coefficient.
There is no multiplicity from a shared spin, whose sign was fixed by
the preceding triangle.

Define
\begin{equation}\label{eq:atriangle}
 a=\E_J\log A_1,\qquad \tau^2=\Var_J(\log A_1).
\end{equation}
Both are finite and $\tau^2>0$. Indeed $\log A_1$ lies between the
largest logarithm of its six summands and that logarithm plus
$\log 6$. Even after selection of the maximizing pair the absolute
logarithms of the denominators are bounded by the maximum of finitely
many $|\log |Y||$ for nondegenerate Gaussian linear forms $Y$.
These have finite second moments. Under multiplication of the three
bonds by a positive scalar $r$, the maximizing pair is unchanged and
$A_1$ scales by $r^{-2}$. The radius of the Gaussian bond vector
is independent of its direction and has a nonconstant logarithm.
Thus the conditional variance given the direction is positive.

\subsection{The two limits}

\begin{proof}[Proof of Theorem~\ref{thm:triangles}]
First fix $m$ and take $\beta=\Gamma^{-n}e^{-ma}$. By
Lemma~\ref{lem:split}, $\beta$ times half the gap converges almost
surely to
\[
 x_m=A(G_m,J)e^{-ma}
   =\exp\!\left(\sum_{i=1}^m(\log A_i-a)\right).
\]
All Gibbs probabilities outside the first two levels tend to zero.
The two surviving probabilities tend to $e^{\pm x_m}/(2\cosh x_m)$.
The functions $p\log p$ and $p\log^2p$ extend continuously to zero
with value zero. Using the representation by $-\log p_k$ from the
introduction gives $S\to h(x_m)$ and $C\to c(x_m)$ almost surely.
Since $S\le n\log 2$ and
\[
 0\le C\le\sum_k p_k\log^2p_k\le 2^n\cdot4/e^2 ,
\]
bounded convergence applies at this fixed size to both entropy
moments and the mean heat capacity.

Now $\log x_m/(\tau\sqrt m)$ converges in law to a standard normal.
Thus $h(x_m)$ converges in law to the equal mixture of point masses at
$0$ and $\log 2$, while $c(e^v)$ tends to zero at both ends.
As in the chain proof, the threshold has limiting probability zero.
Boundedness of these functions gives
$\Var_J h(x_m)\to(\log 2)^2/4$ and $\E_J c(x_m)\to0$.
For each $m$, take $\Gamma_m>0$ small enough that the two quantities
in the theorem differ from their fixed-size limits by at most $1/m$,
also requiring $\Gamma_m<1/m$ and, for $m>1$,
$\Gamma_m<\Gamma_{m-1}$. These deterministic choices give the
claimed simultaneous limits.
\end{proof}

\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.


\begin{thebibliography}{11}
\raggedright
\item[] Equation and page references refer to the listed preprints
except for \cite{IR}, where they refer to the journal article.

\bibitem{AKR}
B.~Altshuler, H.~Krovi and J.~Roland.
Adiabatic quantum optimization fails for random instances of NP-complete problems.
Preprint (2009). \arxiv{0908.2782v2}.

\bibitem{Brouwer}
P.~W. Brouwer, M.~Duckheim, A.~Romito and F.~von Oppen.
Probability distribution of Majorana end-state energies in disordered wires.
\emph{Phys.\ Rev.\ Lett.} \textbf{107} (2011), 196804.
\arxiv{1104.1531v1}. \doi{10.1103/PhysRevLett.107.196804}.

\bibitem{CCL}
E.~A. Carlen, D.~Cordero-Erausquin and E.~H. Lieb.
Asymmetric covariance estimates of Brascamp--Lieb type and related
inequalities for log-concave measures.
\emph{Ann.\ Inst.\ Henri Poincar\'e Probab.\ Stat.} \textbf{49}
(2013), 1--12. \arxiv{1106.0709v2}. \doi{10.1214/11-AIHP462}.

\bibitem{Crawford}
N.~Crawford.
Thermodynamics and universality for mean field quantum spin glasses.
\emph{Commun.\ Math.\ Phys.} \textbf{274} (2007), 821--839.
\arxiv{math-ph/0610031v1}. \doi{10.1007/s00220-007-0263-x}.

\bibitem{FY}
D.~S. Fisher and A.~P. Young.
Distributions of gaps and end-to-end correlations in random transverse-field
Ising spin chains.
\emph{Phys.\ Rev.\ B} \textbf{58} (1998), 9131--9141.
\arxiv{cond-mat/9802246v1}. \doi{10.1103/PhysRevB.58.9131}.

\bibitem{IR}
F.~Igl\'oi and H.~Rieger.
Random transverse Ising spin chain and random walks.
\emph{Phys.\ Rev.\ B} \textbf{57} (1998), 11404--11420.
\arxiv{cond-mat/9709260}. \doi{10.1103/PhysRevB.57.11404}.

\bibitem{Juhasz}
R.~Juh\'asz.
Exact bounds on the energy gap of transverse-field Ising chains by
mapping to random walks.
\emph{Phys.\ Rev.\ B} \textbf{106} (2022), 064204.
\arxiv{2206.11575v2}. \doi{10.1103/PhysRevB.106.064204}.

\bibitem{KL}
S.~Kantha and N.~Laflorencie.
Strong zero modes in random Ising--Majorana chains.
\emph{Phys.\ Rev.\ B} \textbf{114} (2026), 204205.
\arxiv{2603.05313v1}. \doi{10.1103/r775-vl18}.

\bibitem{MMM}
I.~A. Maceira, F.~Mila and M.~M\"uller.
Perturbative approach to tunneling and quantum interferences in spin clusters.
\emph{Phys.\ Rev.\ B} \textbf{101} (2020), 104416.
\arxiv{1912.09689v1}. \doi{10.1103/PhysRevB.101.104416}.

\bibitem{Monthus}
C.~Monthus.
Finite-size scaling properties of random transverse-field Ising chains:
Comparison between canonical and microcanonical ensembles for the disorder.
\emph{Phys.\ Rev.\ B} \textbf{69} (2004), 054431.
\arxiv{cond-mat/0309029v1}. \doi{10.1103/PhysRevB.69.054431}.

\bibitem{MON}
S.~Morita, Y.~Ozeki and H.~Nishimori.
Gauge theory for quantum spin glasses.
\emph{J.\ Phys.\ Soc.\ Jpn.} \textbf{75} (2006), 014001.
\arxiv{cond-mat/0508511v1}. \doi{10.1143/JPSJ.75.014001}.

\end{thebibliography}
\end{document}